\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Smale's mean value problem for two families with three critical points},pdfauthor={PeiFeng Zeng}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\title{Smale's mean value problem for two families with three critical points}
\makeatletter
\let\plainTitle\@title
\renewcommand{\@title}{\parbox{.72\textwidth}{\centering\plainTitle}}
\makeatother
\author{PeiFeng Zeng\\[1pt]\small Hunan University of Technology\\[-1pt]\footnotesize\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
Let $P$ be a complex polynomial with $P(0)=0$, $P'(0)=1$ and exactly three distinct critical points. We prove that $S(P)=\min_{P'(c)=0}|P(c)/c|\le 3/4$ if the critical multiplicities are $(m,1,1)$ or $(h,h,h)$ for positive integers $m,h$. In these two families equality occurs precisely for $P(z)=z-\lambda z^4/4$ with $\lambda\ne 0$. For two simple critical points we eliminate a common angle and certify the resulting inequalities on rational rectangles. For equal multiplicities we combine two exact integrals with a bound obtained by lifting a segment under a cubic. For arbitrary multiplicities we give sufficient conditions for $S(P)<3/4$ in terms of the reciprocals of the critical points. The strict bound also holds if a critical point nearest to the origin has multiplicity at least $164$, or if one multiplicity exceeds an explicit threshold depending only on the other two, regardless of the positions of the critical points.
\end{abstract}

\section{The three-point question}
At a noncritical point $a$ of a polynomial $f$, Smale's mean value problem~\cite{Smale} compares the slopes $(f(c)-f(a))/(c-a)$ at critical points $c$ with $f'(a)$. Replacing $f$ by $P(z)=(f(a+z)-f(a))/f'(a)$ gives the normalization in the abstract. Throughout, $c_1,c_2,c_3$ are the distinct zeros of $P'$, of multiplicities $m_1,m_2,m_3$. Thus $c_i\ne0$ and $\deg P=1+\sum_i m_i$. Write
\[
 v_i=1/c_i,\qquad P'(z)=\prod_{i=1}^3(1-v_i z)^{m_i},\qquad
 I_i=\frac{P(c_i)}{c_i}=\int_0^1 P'(tc_i)\,dt,\qquad S(P)=\min_i|I_i|.
\]
For $d\ne0$, replacing $P(z)$ by $P(dz)/d$ preserves all three quotients.

Lawless~\cite[\S16, pp.~29--30]{Lawless} asks whether the supremum $S_3(n)$ of $S(P)$ in degree $n$ is at most $3/4$. The split $(n-3,1,1)$ occurs in his lower bound (Theorem~16.2). We treat this split without the symmetry of that construction, and also the equal split. The quartic bound is classical (see~\cite[p.~97]{FS} and~\cite[p.~29]{Lawless}); we include a weighted estimate that gives the equality case.

\begin{theorem}\label{main}
If, up to permutation, $(m_1,m_2,m_3)=(m,1,1)$ or $(h,h,h)$ with $m,h\ge1$, then $S(P)\le3/4$. Equality holds if and only if all three multiplicities are one and $P(z)=z-\lambda z^4/4$ for some $\lambda\in\mathbb C\setminus\{0\}$.
\end{theorem}

\begin{theorem}\label{near}
If $|c_i|=\min_j|c_j|$ and $m_i\ge164$ for some $i$, then $S(P)<3/4$. In particular this holds if all three multiplicities are at least $164$.
\end{theorem}

Theorem~\ref{near} requires the large multiplicity at a nearest point. Section~\ref{further} gives two other ways to obtain a strict bound: tests on the vectors $1/c_i$ and a threshold for one multiplicity in terms of the other two. The latter does not require any ordering of the distances $|c_i|$. We do not settle the bound for arbitrary triples or the asymptotic question in~\cite[Conjecture~16.3]{Lawless}.

\section{Equal multiplicities}\label{equal}
Suppose $m_1=m_2=m_3=h$. Set $w_i=|v_i|^2$, $W=\sum_i w_i$, $B=\sum_i v_i$ and
\[
 p_i=1-\frac{\re(B\bar v_i)}{w_i},\qquad q_i=\frac{W/w_i-1}{2},\qquad
 G_i(t)=(1-t)(1+p_it+q_it^2).
\]
For $0\le t\le1$ the product of the two moduli $|1-tv_j/v_i|$, $j\ne i$, is at most half the sum of their squares, namely $1+p_it+q_it^2$. Hence $|I_i|\le\int_0^1G_i(t)^h\,dt$.

\subsection{The quartic and its equality case}
For $h=1$ integration gives $|I_i|\le1/2+p_i/6+q_i/12$. Since $\sum_i w_i p_i=W-|B|^2$ and $\sum_i w_i q_i=W$,
\begin{equation}\label{quartic}
 S(P)\le \frac{1}{W}\sum_i w_i|I_i|\le\frac34-\frac{|B|^2}{6W}.
\end{equation}
If $S(P)=3/4$, then $B=0$ and positivity of the weights forces all three moduli and their individual upper bounds to equal $3/4$. Thus $p_i=1$, $q_i=1$ and $w_i=W/3$ for every $i$. Three equal-length nonzero vectors summing to zero are separated by angles $2\pi/3$: square $|v_i+v_j|=|v_k|$ for each pair. Consequently $P'(z)=1-\lambda z^3$ with $\lambda\ne0$. Conversely, at each critical point of $z-\lambda z^4/4$ one has $\lambda c_i^3=1$ and $I_i=3/4$.

\subsection{Two endpoint integrals}\label{endpoints}
Choose $i$ maximizing $3w_i+4\re(B\bar v_i)$. Its value is at least the average $W+4|B|^2/3$, so
\[
 2p_i+q_i\le3,\qquad W/w_i\le3+4x-4x^2/3\le6,\qquad x=|B|/|v_i|.
\]
In particular $q_i\le5/2$. Also $p_i=-\re\sum_{j\ne i}v_j/v_i\le2\sqrt{q_i}$ by Cauchy--Schwarz. If $p_i>0$ then $p_i^2/4+2p_i\le3$, whence $p_i\le2\sqrt7-4<31/24$. For $p=\max(1/4,p_i)$ we therefore have $1/4\le p\le31/24$ and $q_i\le3-2p$. It follows that
\[
 0\le G_i(t)\le H_p(t):=(1-t)(1+pt+(3-2p)t^2).
\]
Write $J_k(p)=\int_0^1 H_p(t)^k\,dt$. We have $J_1(p)=3/4$, and $J_{54}$ is convex in $p$ since $H_p$ is affine and nonnegative throughout the interval. At both endpoints $J_{54}<37/50$. Here is the entire rational calculation: expand the trinomial and use $\int_0^1t^j(1-t)^k\,dt=j!k!/(j+k+1)!$ (by integration by parts). In the pseudocode, all loop limits are inclusive, division is rational and $C(n,r)=\binom nr$.
\begin{small}
\begin{verbatim}
for (p, expected) in [(1/4, 3092676), (31/24, 73959935)]:
    J = 0
    for a = 0,...,54:
        for b = 0,...,54-a:
            j = a + 2*b
            M = C(54,a)*C(54-a,b)*p^a*(3-2*p)^b
            J = J + M*j!*54!/(j+55)!
    assert 50*J < 37 and ceil(10^8*J) == expected
    output ceil(10^8*J)                 # 3092676, 73959935
\end{verbatim}
\end{small}
By convexity the same strict bound holds for every allowed $p$. For $2\le h\le54$, put $\theta=(h-1)/53$. H\"older's inequality (or direct evaluation at $h=54$) gives
\[
 |I_i|\le J_h(p)\le J_1(p)^{1-\theta}J_{54}(p)^\theta<3/4.
\]

\subsection{A cubic lift for large powers}
The straight segments need not control high powers of $G_i$. Instead we choose a path on which the cubic factor of $P'$ runs from $1$ to $0$ along the real axis.

\begin{proposition}\label{lift}
For equal multiplicities $h\ge1$, some critical point $c$ satisfies
\[
 \Phi\bigl(|P(c)/c|\bigr)\le\frac1{h+1},\qquad
 \Phi(r)=\frac{3r^3}{16+30r+17r^2}\quad(r\ge0).
\]
In particular $S(P)<3/4$ for $h\ge37$ and $S(P)<2/3$ for $h\ge49$.
\end{proposition}
\begin{proof}
Set $Q(z)=\prod_j(1-v_jz)$ and $F=1-Q$, so $P'=Q^h$. There is an absolutely continuous path $\gamma$ starting at $0$ with $F(\gamma(t))=t$ on $[0,1]$. Indeed, subdivide at the critical values of $F$ in the interval. Over each open subinterval a local inverse continues since a polynomial is proper and there are no critical values there. At a subdivision point $t_0$ the one-sided cluster set is connected (an intersection of nested compact connected sets in $F^{-1}([0,1])$) and lies in the finite fiber over $t_0$, hence is a singleton. At any such limit $z_0$, a local coordinate $\xi$ gives $F(z)-t_0=\xi(z)^k$ by taking a $k$th root of the nonvanishing factor. This also starts the lift at $0$ even if $F'(0)=0$, and allows continuation on the next interval. The one-sided derivatives are $O(|t-t_0|^{1/k-1})$, hence integrable, proving absolute continuity.

Now $c=\gamma(1)$ is a zero of $Q$. Put $w=\gamma/c$ and $f(z)=F(cz)$. Then $w(0)=0$, $w(1)=1$, $f(w(t))=t$ and integration by parts gives
\begin{equation}\label{average}
 \frac{P(c)}c=\int_0^1 (1-t)^h w'(t)\,dt
 =\int_0^1 w(t)\,d\mu(t),\qquad d\mu(t)=h(1-t)^{h-1}\,dt.
\end{equation}
Write $f'(z)=a(z-\alpha)(z-\beta)$, $A=|\alpha|$, $B_0=|\beta|$. On the straight segment from $0$ to $1$ we obtain
\begin{equation}\label{line}
 1=|f(1)-f(0)|\le |a|\bigl(1/3+(A+B_0)/2+AB_0\bigr).
\end{equation}
In contrast, along the lift the image has length exactly $t$ up to time $t$. Let $\rho=|w|$ and $R=\rho(t)>0$ for $t>0$. Since $|\rho'|\le|w'|$ almost everywhere,
\begin{align*}
 t&=\int_0^t |f'(w(s))|\,|w'(s)|\,ds\\
 &\ge |a|\int_0^t |(\rho(s)-A)(\rho(s)-B_0)|\,|\rho'(s)|\,ds
 \ge |a|\int_0^R |(x-A)(x-B_0)|\,dx.
\end{align*}
The last step replaces $|\rho'|$ by $\rho'$ and uses a primitive; $\rho$ need not be monotone. Put $p=(A+B_0)/R$, $q=AB_0/R^2$ and $L=\int_0^1|x^2-px+q|\,dx$. Thus $t\ge |a|R^3 L$.

To bound the coefficients by $L$, integrate $x^2-px+q$ against the three functions below. Each integral has modulus at most $L$; the entries are moments over $[0,1]$.
\[
\begin{array}{c|ccc}
 \sigma&\int\sigma&\int x\sigma&\int x^2\sigma\\\hline
 1-2\mathbf1_{[1/4,3/4]}&0&0&1/16\\
 1-2\mathbf1_{[0,1/2]}&0&1/4&1/4\\
 1&1&1/2&1/3
\end{array}
\]
Thus $1\le16L$, $p\le1+4L\le20L$ and $q\le L+p/2-1/3\le3L+1/6\le17L/3$. Substitution in~\eqref{line} yields
\[
 1\le |a|L(16+30R+17R^2)/3,\qquad \Phi(|w(t)|)\le t.
\]
The latter also holds at zero. With $D=16+30r+17r^2$,
\[
 \Phi'(r)=\frac{3r^2(48+60r+17r^2)}{D^2},\qquad
 \Phi''(r)=\frac{24r(192+360r+157r^2)}{D^3}.
\]
Hence $\Phi$ is increasing and convex. Applying the triangle inequality and Jensen's inequality to the probability measure in~\eqref{average} gives
\[
 \Phi(|P(c)/c|)\le\Phi\left(\int |w|\,d\mu\right)
 \le\int\Phi(|w|)\,d\mu\le\int t\,d\mu=1/(h+1).
\]
Finally $\Phi(3/4)=81/3076>1/38$ and $\Phi(2/3)=1/49>1/50$.
\end{proof}
This completes the equal-multiplicity part of Theorem~\ref{main}.

\section{One multiple and two simple critical points}\label{two}
Let $m\ge2$. Normalize the multiple point to $1$, so
\[
 P'(z)=(1-z)^m(1-z/a)(1-z/b),\qquad 0<|a|\le|b|.
\]
Suppose for a contradiction that $S(P)\ge3/4$. Write
\[
 x=-ma=r e^{i(\psi+\theta)},\qquad y=-mb=s e^{i(\psi-\theta)},\qquad q=r/s,\quad u=\cos\theta,
\]
choosing $2\theta\in[-\pi,\pi]$ to be an argument of $x/y$. Then $0<q\le1$, $0\le u\le1$. We bound the radii using the multiple point, then remove the common angle $\psi$ using both simple points.

\subsection{Bounds on the radii and the remainders}
Integration gives
\[
 (m+1)P(1)=1+\frac{m}{m+2}\left(\frac1x+\frac1y\right)
 +\frac{2m^2}{(m+2)(m+3)xy}.
\]
The sum of the last two terms has modulus at least $(3m-1)/4$. Put $\Delta(t,u)=\sqrt{(1-t)^2+4tu^2}$. Using $r|1/x+1/y|=|1+x/y|=\Delta(q,u)$ and then interchanging $x,y$, we get, for $(z,t)=(r,q)$ or $(s,1/q)$,
\begin{equation}\label{radius}
 z^2\le\alpha_m z\Delta(t,u)+\beta_m t,\qquad
 \alpha_m=\frac{4m}{(m+2)(3m-1)},\qquad \beta_m=\frac{2m\alpha_m}{m+3}.
\end{equation}
Both coefficients decrease for $m\ge2$: on taking common denominators the numerators of the differences from the next terms are $4(3m^2+3m+2)$ and $8(3m^3-3m^2-m+2)$, respectively. We use the following upper bounds $\alpha,\beta$ and tail constants $K$:
\begin{equation}\label{rows}
\begin{array}{c|ccc|c}
 &\alpha&\beta&K&\text{condition for the tail bound}\\\hline
 m=2&2/5&8/25&1/4&\text{none}\\
 m=3&3/10&3/10&4/9&z\le1\\
 m\ge4&8/33&64/231&2/3&z\le1
\end{array}
\end{equation}
Take $(d,z,t,\phi)=(a,r,q,\theta)$ or $(b,s,1/q,-\theta)$. Put $w=-md=z e^{i(\psi+\phi)}$ and $p=t e^{2i\phi}$, the ratio of $d$ to the other simple point. Then
\begin{align*}
 F_d:=12P(d)/d&=12\int_0^1(1+w\tau/m)^m(1-\tau)(1-p\tau)\,d\tau\\
 &=12\sum_{k=0}^m \binom mk\frac{w^k}{m^k}
 \left(\frac1{(k+1)(k+2)}-\frac{p}{(k+2)(k+3)}\right).
\end{align*}
Under the condition in~\eqref{rows},
\begin{equation}\label{tail}
 L=2(3-p)+w(2-p),\qquad |F_d-L|\le T(z,t):=Kz^2(1+3t/5).
\end{equation}
Indeed $L$ comprises $k=0,1$. Bounding the two fractions separately, the $k=2$ bound is $(m-1)z^2(1+3t/5)/(2m)$, which suffices for $m=2$. For $m\ge3$, $z\le1$ and $2\le k<m$, the respective ratios of successive bounds are
\[
 \frac{m-k}{m}\frac z{k+3},\qquad
 \frac{m-k}{m}\frac{z(k+2)}{(k+1)(k+4)}.
\]
Both are at most $1/4$, so multiplying the initial bounds by $4/3$ proves~\eqref{tail}.

\subsection{Eliminating the common angle}
Let $C_j(t,u)=|j-p|^2=(j+t)^2-4jtu^2$ and $N(t,u)=6+t^2+(5-12u^2)t$. Since $|F_d|\ge9$, a necessary condition at either point where~\eqref{tail} applies is
\begin{equation}\label{single}
 2\sqrt{C_3}+z\sqrt{C_2}+T-9\ge0.
\end{equation}
For $q\le2/3$ or $u\ge7/10$ we will use only $d=a$. In the remaining rectangle $2/3\le q\le1$, $0\le u\le7/10$, both values of $t$ lie in $[2/3,3/2]$. There $N$ is positive and increasing in $t$, since $5-12u^2\ge-22/25$. Expanding the cross term gives
\begin{align*}
 e^{i\phi}(3-\bar p)(2-p)&=(6+t^2)e^{i\phi}-3te^{3i\phi}-2te^{-i\phi}
 =u(N+2t)+iN\sin\phi,\\
 |L|^2&=4C_3+z^2C_2+4z\bigl(u(N+2t)\cos\psi-N\sin\phi\sin\psi\bigr).
\end{align*}
For $T<9$ we have $|L|\ge9-T>0$. Using $\cos\psi\le1$, we obtain
\[
 E=4C_3+z^2C_2+4zu(N+2t)-(9-T)^2,\qquad
 G(z,t,u):=E/N\ge4z\sin\phi\sin\psi.
\]
The two values of $\phi$ are opposite and $qs=r$. Adding the inequalities with weights $1,q$ therefore gives the necessary condition
\begin{equation}\label{joint}
 G(r,q,u)+qG(s,1/q,u)\ge0.
\end{equation}
This cancellation uses the actual radii, before either is replaced by an upper bound.

\subsection{A rational rectangle certificate}\label{grid}
We give the complete fixed grid check. For a nonnegative rational $v$ let
\[
 R(v)=\frac{\operatorname{isqrt}(\lfloor 10^{10}v\rfloor)+1}{10^5},
\]
where $\operatorname{isqrt}$ takes the integer part of the square root. Thus $R(v)>\sqrt v$. In a box $X=[A,B]\times[C,D]$ for $(t,u)$ compute
\begin{align*}
 H&=\tfrac\alpha2 R\left(\max_{t\in\{A,B\}}((1-t)^2+4tD^2)\right),&
 Z&=H+R(H^2+\beta B),\\
 U_j&=\max\{C_j(A,C),C_j(B,C)\}\quad(j=2,3),&
 V&=KZ^2(1+3B/5).
\end{align*}
The endpoint maxima suffice by convexity in $t$, since $\Delta^2$ increases and $C_j$ decreases weakly with $u$. The positive root bound in~\eqref{radius} gives $z\le Z$, hence $T\le V$. Every call checks $V<9$ and, except in the first row of~\eqref{rows}, $Z\le1$. The latter is checked only for the point or points actually used.

For a single point the left side of~\eqref{single} is at most $2R(U_3)+ZR(U_2)+V-9$. For the joint test we have $0<n_-=N(A,D)\le N\le N(B,C)=n_+$, and
\[
 E\le e:=4U_3+Z^2U_2+4ZD(n_++2B)-(9-V)^2.
\]
Thus an upper bound for $G$ is $e/n_-$ if $e\ge0$, but $e/n_+$ if $e<0$. For the second point use the reciprocal interval $[1/B,1/A]$. The maximum of the resulting constant bound times $q$ is attained at an endpoint, regardless of its sign.

The three regions for $(q,u)$, in order, are
\[
 \underbrace{[0,2/3]\times[0,1]}_{\text{single}},\qquad
 \underbrace{[2/3,1]\times[7/10,1]}_{\text{single}},\qquad
 \underbrace{[2/3,1]\times[0,7/10]}_{\text{joint}}.
\]
They cover the unit square; zero is used only as a lower endpoint in the single test. In the following pseudocode \texttt{bounds} computes $Z,V,U_2,U_3$ as above, including the two domain checks. All operations other than integer rounding are exact rational operations.
\begin{small}
\begin{verbatim}
ratio(A,B,C,D):
    Z,V,U2,U3 = bounds(A,B,C,D)
    lo,hi = N(A,D),N(B,C)
    assert 0 < lo <= hi
    e = 4*U3 + Z^2*U2 + 4*Z*D*(hi+2*B) - (9-V)^2
    return e/lo if e >= 0 else e/hi

for each row (alpha,beta,K) and each region [a,b] x [c,d]:
    dq,du = (b-a)/32,(d-c)/32
    W = -infinity
    for i,j = 0,...,31 independently:
        A,B = a+i*dq,a+(i+1)*dq
        C,D = c+j*du,c+(j+1)*du
        if single:
            Z,V,U2,U3 = bounds(A,B,C,D)
            U = 2*R(U3) + Z*R(U2) + V - 9
        else:
            g = ratio(1/B,1/A,C,D)
            U = ratio(A,B,C,D) + max(A*g,B*g)
        W = max(W,U)
    assert W < -1/20
    output ceil(10^5*W)
\end{verbatim}
\end{small}
The nine outputs are
\[
\begin{array}{c|rrr}
 &\text{first region}&\text{second region}&\text{third region}\\\hline
 m=2&-11618&-23555&-5370\\
 m=3&-15973&-37790&-13464\\
 m\ge4&-18573&-44012&-9281
\end{array}
\]
Each of the $9\cdot32^2$ closed boxes thus contradicts~\eqref{single} or~\eqref{joint} throughout. The margin concerns these tests, not $3/4-S(P)$. By~\eqref{rows} the last row covers every $m\ge4$. This proves strict inequality for $m\ge2$ and completes Theorem~\ref{main}.

\section{A high multiplicity at a nearest point}
We prove Theorem~\ref{near}. Take the indicated point to be $c_1=1$ by scaling. Then $v_1=1$ and $|v_i|\le1$. Assume $S(P)\ge3/4$, and put $Z_j=\sum_i m_i v_i^j$, $A=Z_1$, $R=4/3$.

\subsection{Three moments from an inverse branch}
All critical values have modulus at least $3/4$ since $|c_i|\ge1$. Thus the inverse branch $g(0)=0$, $P(g(w))=w$, is univalent on $|w|<3/4$: a proper polynomial map is a covering over the complement of its critical values, and the disk is simply connected. The function $H(w)=1/g(1/w)$ is univalent and nonzero on $|w|>R$. Write
\[
 H(w)=w-A/2+b_1/w+b_2/w^2+O(w^{-3}).
\]
Indeed, for $P(z)=z+az^2+bz^3+cz^4+\cdots$, expansion of $P'$ gives
\[
 a=-A/2,\qquad b=(A^2-Z_2)/6,\qquad c=-(A^3-3AZ_2+2Z_3)/24.
\]
Comparing coefficients in $P(1/H(w))=1/w$ gives constant term $a$ in $H$, $b_1=b-a^2$ and $b_2=c-3ab+2a^3$. Equivalently,
\begin{equation}\label{coeff}
 Z_2=-A^2/2-6b_1,\qquad Z_3=A^3/4+9Ab_1-12b_2.
\end{equation}
For completeness, if $K(\zeta)=\zeta+a_0+\sum_{j\ge1}a_j\zeta^{-j}$ is univalent on $|\zeta|>1$, then $\sum j|a_j|^2\le1$. For $r>1$ the image of the positively oriented circle of radius $r$ is a simple closed curve, positively oriented by the normalization at infinity. Its enclosed area, computed by $\frac1{2i}\oint\overline K\,dK$, is $\pi(r^2-\sum_{j\ge1}j|a_j|^2 r^{-2j})\ge0$; let $r\downarrow1$. Apply this first to $H(R\zeta)/R$ and then to
\[
 K(\zeta)=\sqrt{H(R\zeta^2)/R}=\zeta-\frac{A}{4R\zeta}+O(\zeta^{-3}).
\]
The radicand divided by $\zeta^2$ is nonvanishing on the exterior disk including infinity, where its value is one. Its square root normalized there is even. Thus $K$ is odd and nonzero, and injectivity follows by squaring and using injectivity of $H$. We obtain
\[
 \frac{|b_1|^2}{R^4}+\frac{2|b_2|^2}{R^6}\le1,\qquad |A|\le4R=16/3.
\]
By~\eqref{coeff} and Cauchy--Schwarz,
\begin{equation}\label{moments}
 |Z_2|\le224/9<25,\qquad
 |Z_3|\le |A|^3/4+\sqrt{81|A|^2R^4+72R^6}<38+88=126,
\end{equation}
since the radicand is at most $622592/81<88^2$.

\subsection{The other two points}
Write $m=m_1\ge164$, $b=m_2$, $c=m_3$, $y=v_2$, $z=v_3$, $d=b+c$. Put
\[
 U=A-m=by+cz,\quad V=Z_2-m=by^2+cz^2,\quad
 D=V-U^2/d=\frac{bc}{d}(y-z)^2.
\]
Substituting $y=U/d+c(y-z)/d$, $z=U/d-b(y-z)/d$ in $Z_3=m+by^3+cz^3$ gives
\begin{equation}\label{third}
 Z_3=m+3UV/d-2U^3/d^2+\frac{c-b}{d}(y-z)D.
\end{equation}
Since $|A|<6$ and $|Z_2|<25$, we have
\begin{align*}
 \re(UV)&\ge(m-6)(m-25)-6\cdot25=m(m-31),\\
 -\re(U^3)&=(-\re U)\bigl((\re U)^2-3(\im U)^2\bigr)
 \ge(m-6)((m-6)^2-108).
\end{align*}
Also $\re(U^2)>0$ and $\re V<0$, so $\re D<0$. Writing $y-z=x+it$ gives $x^2<t^2$ and hence
\[
 |\re((x+it)^3)|=|x|(3t^2-x^2)\le\tfrac32 |t|\,|\im((x+it)^2)|.
\]
If $c\ge b$, then $|c-b|\,|t|/d\le c|t|/d=|\im(y-U/d)|\le1+6/d$; for $b>c$ use $z$ instead. Moreover $|\im D|\le25+12(m+6)/d$ by the formula for $D$. Thus the real part of the last term in~\eqref{third} has modulus at most
\[
 \tfrac32(1+6/d)(25+12(m+6)/d)=75/2+(18m+333)/d+108(m+6)/d^2.
\]
Combining these estimates and writing $s=m-164\ge0$ yields
\begin{align*}
 \re Z_3&\ge m-75/2+\frac{3m(m-31)-18m-333}{d}
 +\frac{2(m-6)((m-6)^2-108)-108(m+6)}{d^2}\\
 &=m-75/2+\frac{3s^2+873s+62151}{d}
 +\frac{2s^3+948s^2+149460s+7836136}{d^2}>126.
\end{align*}
This contradicts~\eqref{moments} and proves Theorem~\ref{near}.

\section{Two further sufficient conditions}\label{further}
The next two propositions impose no ordering on the distances $|c_i|$. Both use $\omega(t)=(1-t)e^t$, which decreases from $1$ to $0$ on $[0,1]$. With $x=11/10$ we have
\begin{equation}\label{exp-integral}
 e-2=\int_0^1\omega(t)\,dt < \int_0^1(1-t)e^{xt}\,dt
 =\frac{e^x-1-x}{x^2}<\frac{181}{242}<\frac34.
\end{equation}
Indeed, the ratio of successive terms of the exponential series from the term of degree eight onward is at most $11/90$, so
\[
 e^x\le\sum_{k=0}^7\frac{x^k}{k!}+\frac{x^8}{8!}\frac{1}{1-11/90}<\frac{601}{200}.
\]

\subsection{Reciprocal vectors}
Write $w_i=|v_i|^2$, $A=\sum_i m_i v_i$, $B=\sum_i v_i$ and $W_*=\sum_i m_i w_i$.
\begin{proposition}\label{reciprocals}
Either of the conditions
\[
 \re(A\bar B)\ge W_*\qquad\text{or}\qquad
 2|A|^2\ge \Bigl(\sum_i m_i\Bigr)W_*-\sum_i m_i^2w_i
\]
implies $S(P)\le e-2<3/4$.
\end{proposition}
\begin{proof}
Put $D_i=2\re(A\bar v_i)-(W_*-m_iw_i)$. Summing first with unit weights and then with weights $m_i$ gives
\begin{align*}
 \sum_i D_i&=2\re(A\bar B)-2W_*,\\
 \sum_i m_i D_i&=2|A|^2-\Bigl(\sum_i m_i\Bigr)W_*+\sum_i m_i^2w_i.
\end{align*}
Thus either hypothesis gives an index $i$ with $D_i\ge0$. Keep the factor $(1-t)^{m_i}$ and apply $|1-z|^2\le\exp(-2\re z+|z|^2)$ to the other factors with $z=tv_j/v_i$. For $0\le t\le1$ this gives
\begin{align*}
 |P'(tc_i)|&\le (1-t)^{m_i}\exp\left(m_i t-\frac{\re(A\bar v_i)}{w_i}t
                  +\frac{W_*-m_iw_i}{2w_i}t^2\right)\\
 &\le \omega(t)^{m_i}\le\omega(t),
\end{align*}
since $t^2\le t$ and $2\re(A\bar v_i)\ge W_*-m_iw_i$. Integration gives the claim by~\eqref{exp-integral}.
\end{proof}

\subsection{Two fixed multiplicities}
\begin{proposition}\label{fixed-pair}
Let $(m_1,m_2,m_3)=(a,b,m)$, put $s=a+b$, $M=\max(a,b)$, and define
\[
 L_{a,b}=\sum_{j=0}^s\binom{s}{j}\left(\frac{20M}{s}\right)^j j!.
\]
If $m+1>4L_{a,b}/3$, then $S(P)<3/4$ for all positions of the three distinct critical points.
\end{proposition}
\begin{proof}
Let $D=\max(a|v_1|,b|v_2|)$. If $m|v_3|\le D/(10M)$, choose $i\in\{1,2\}$ with $m_i|v_i|=D$ and let $j$ be the other index in $\{1,2\}$. Then
\[
 m_j|v_j/v_i|\le m_i,\qquad m|v_3/v_i|\le m_i/(10M)\le1/10.
\]
Using $|1-z|\le e^{|z|}$ for these two factors gives
\[
 |P'(tc_i)|\le \omega(t)^{m_i}e^{t/10}\le (1-t)e^{11t/10}.
\]
Hence $|I_i|<3/4$ by~\eqref{exp-integral}.

If $m|v_3|>D/(10M)$, then $a|v_1|+b|v_2|\le2D<20Mm|v_3|$. At $c_3$ the triangle inequality and the arithmetic--geometric mean inequality with weights $a/s,b/s$ give
\begin{align*}
 |P'(tc_3)|&\le (1-t)^m(1+t|v_1/v_3|)^a(1+t|v_2/v_3|)^b\\
 &\le (1-t)^m\left(1+\frac{a|v_1|+b|v_2|}{s|v_3|}t\right)^s
 \le (1-t)^m\left(1+\frac{20Mm}{s}t\right)^s.
\end{align*}
For $0\le j\le s$ the beta integral gives
\[
 m^j\int_0^1(1-t)^m t^j\,dt
 =\frac{j!}{m+1}\prod_{k=2}^{j+1}\frac{m}{m+k}\le\frac{j!}{m+1},
\]
where the product is empty for $j=0$. Expanding the last power and integrating term by term yields $|I_3|\le L_{a,b}/(m+1)<3/4$.
\end{proof}

\paragraph{A sharper split for two simple points.}
Since $L_{1,1}=221$, Proposition~\ref{fixed-pair} applies to $(1,1,m)$ for $m\ge294$. A direct estimate gives $S(P)<3/4$ already for $m\ge35$ without the grid of Section~\ref{grid}. Normalize the multiple point to $1$ and denote the simple points by $\alpha,\beta$ with $|\alpha|\le|\beta|$. Put $R=1/|\alpha|$.

If $R\ge10m/3$, then $|1-t\alpha/\beta|\le1+t$ and $|1-t\alpha|^m\le e^{3t/10}$. For $0\le x\le3/10$ and $k\ge2$ we have $x^{k+1}/(k+1)!\le (x^k/k!)/10$, so $e^x\le1+x+5x^2/9$. Hence
\[
 \left|\frac{P(\alpha)}{\alpha}\right|\le\int_0^1(1-t^2)e^{3t/10}\,dt
 \le\frac23+\frac3{40}+\frac1{150}=\frac{449}{600}<\frac34.
\]
If $R<10m/3$, both reciprocal moduli are at most $R$, so
\[
 |P(1)|\le\int_0^1(1-t)^m(1+10mt/3)^2\,dt
 =\frac{1}{m+1}\left(1+\frac{20m}{3(m+2)}+\frac{200m^2}{9(m+2)(m+3)}\right).
\]
Subtracting the right side from $3/4$ and writing $u=m-35\ge0$ gives
\[
 \frac{27u^3+1921u^2+34642u+16816}{36(m+1)(m+2)(m+3)}>0.
\]

\section*{Verification and methodology}
From \texttt{anc/}, run the two scripts with Python 3.8 or later. The file \texttt{verify\_equal.py} checks the endpoint integrals and their reported ceilings in Section~\ref{endpoints}. The file \texttt{verify\_small\_m.py} checks the grid in Section~\ref{grid} and a second, adaptive subdivision; the grid alone suffices.

OpenAI Codex (GPT-5 family) was used extensively for mathematical development, checking arguments and computations, consulting the literature and drafting the manuscript. OpenAI ChatGPT (6.3 Astra) was also used. The author reports having carried out partial manual checks with AI assistance. No complete independent human review is claimed. The scripts check only the stated finite calculations. The proofs have not been formalized in Lean. No claim of priority is made.


\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{FS} E. Fujikawa and T. Sugawa, Geometric function theory and Smale's mean value conjecture, \emph{Proc. Japan Acad. Ser. A Math. Sci.} \textbf{82} (2006), 97--100. \href{https://doi.org/10.3792/pjaa.82.97}{DOI}.
\bibitem{Lawless} P. Lawless, The mean value problems of Smale and Dubinin-Sugawa for polynomials with two critical points, preprint (2026), \href{https://arxiv.org/abs/2612.43618v1}{arXiv:2612.43618v1}.
\bibitem{Smale} S. Smale, The fundamental theorem of algebra and complexity theory, \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{4} (1981), 1--36. \href{https://doi.org/10.1090/S0273-0979-1981-14858-8}{DOI}.
\end{thebibliography}
\end{document}